\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newcommand{\T}{\mathbb T}

\title{Directional density persistence and mixing in\\ prescribed triaxial magnetic transport}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China\\ \small ORCID: \href{https://orcid.org/0009-0004-1291-515X}{0009-0004-1291-515X}\\ \small \texttt{lintao\_mailbox@163.com}}
\date{}
\begin{document}
\maketitle
\begin{abstract}
For a relativistic collisionless particle distribution on a prescribed expanding Bianchi I torus with a constant coordinate magnetic two-form, we prove a directional dichotomy for transverse spatial density contrast at a fixed unequal expansion tuple. Every fixed transverse Fourier mode with a nonzero component along the slower-expanding transverse axis decays, whereas pure faster-axis modes converge and may have nonzero limits. The proof combines exact magnetic displacement identities with an action-dependent finite-time phase twist preserving momentum volume. The twist yields an absolutely continuous limiting angular distribution without assuming a differentiable asymptotic scattering chart. Smooth nonnegative examples establish persistence and disprove uniform mixing over a class bounded only in support and amplitude. The result concerns passive transport, not self-consistent nonlinear damping.
\end{abstract}

\section{Model and result}
Expansion can dilute proper density even if spatial contrast persists. A magnetic field can further alter contrast through a transverse displacement whose asymptotics differ profoundly from those of the gyrophase. We ask which transverse Fourier modes of the particle count actually mix, rather than whether the accumulated rotation diverges.

Consider the normalized Bianchi I time coordinate and metric
\begin{equation}
 ds^2=-dt^2+\sum_{i=1}^3 a_i(t)^2(dx^i)^2,\quad
 a_i=t^{q_i},\quad (q_1,q_2,q_3)=(1/6,3/20,1/12),\quad t\ge1.
\end{equation}
The spatial torus is $(\mathbb R/2\pi\mathbb Z)^3$ with normalized Haar measure $dx$. The external field has constant covariant component $F_{12}=B_0\ne0$ and all other independent components zero. Neither metric nor field responds to the particles. The closed magnetic two-form is defined on the torus without requiring a globally periodic vector potential. We use unit mass and charge, covariant mechanical momentum $p$, fixed finite $c>0$ and signed $\beta=B_0/c$. In normalized time the metric is displayed above; with dimensional time the time component is restored to $-c^2dt^2$. The constants are retained in the exact mechanical equations below, not sent to a limit. Write
\[
 s=q_1+q_2=19/60,\qquad \alpha=(q_1-q_2)/2=1/120,
 \qquad Q=\sum_iq_i=2/5.
\]
The initial distribution $f_1=f(1)$ is smooth, fixed independently of observation time, and supported in momentum in a compact set $K$ satisfying
\[
 0<r_-\le |(p_1,p_2)|\le r_+<\infty,\qquad |p_3|\le Z.
\]
The distribution $f$ is transported by the exact Lorentz characteristics. Let $n_{\rm phys}$ be the proper particle number density in the comoving orthonormal frame. The comoving count and Fourier convention are
\[
 n(t,x)=t^Q n_{\rm phys}(t,x)=\int f(t,x,p)\,dp,\qquad
 \widehat n(t,k)=\int_{\T^3}e^{-ik\cdot x}n(t,x)\,dx .
\]
The equality with the mechanical momentum integral is derived below. For nonnegative data of positive total count, dividing nonzero coefficients by the conserved mean gives the normalized contrast.

\begin{theorem}[Directional density dichotomy]\label{thm:main}
At this tuple, fix $k=(k_1,k_2,0)\in\mathbb Z^3$, $k\ne0$. If $k_2=0$, then
\begin{equation}\label{eq:fast}
 \widehat n(t,k)\longrightarrow \int\widehat f_1(k,p)
    e^{-ik_1p_2/\beta}\,dp ,
\end{equation}
with an error $O(t^{-\alpha})$ for a fixed momentum support and weight bound. Smooth nonnegative data can give a strictly nonzero limit. If $k_2\ne0$, then
\begin{equation}\label{eq:slow}
 \widehat n(t,k)\longrightarrow0 .
\end{equation}
This is fixed-data convergence; in general it admits no uniform vanishing modulus over the class with bounds only on momentum support and distribution amplitude.
\end{theorem}

\section{Exact mechanics and the measured density}
The covariant mechanical momentum equation has no spatial metric derivative term, by spatial homogeneity. The exact relativistic Lorentz force with zero electric field gives
\begin{equation}\label{eq:lorentz}
 \gamma=\sqrt{1+c^{-2}\sum_i p_i^2t^{-2q_i}},\qquad
 v_i=\dot x_i=p_it^{-2q_i}/\gamma,\qquad
 \dot p_1=\beta v_2,\quad \dot p_2=-\beta v_1,\quad \dot p_3=0.
\end{equation}
In particular, with the time-dependent mechanical Hamiltonian $H=c^2\gamma$, $\partial_{p_i}H=v_i$ and magnetic bracket $\{p_1,p_2\}=\beta$, the transverse momentum equations have exactly the displayed signs. This is equivalent to the covariant Lorentz law (cf. \cite{trent}, Eq.~(1)) with the prescribed two-form; the force is not a guiding-center approximation. The mixed derivatives of $H$ imply $\operatorname{div}_p\dot p=0$. Velocities obey $|v_i|\le c/a_i$, hence the flow exists and is invertible on each finite time interval, also backwards. The transverse origin is invariant; uniqueness prevents a nonzero transverse orbit from reaching it. Jacobi's determinant equation gives preservation of Lebesgue momentum volume $dp$. The full phase flow has the triangular form
\[
 (x,p)=(x^0+X(t,p^0),p(t,p^0)),
\]
and preserves $dx\,dp^0$. Integrating the two momentum equations on the lifted torus gives the exact displacements
\begin{equation}\label{eq:disp}
 X_1=-(p_2(t)-p_2^0)/\beta,\qquad
 X_2=(p_1(t)-p_1^0)/\beta.
\end{equation}

The proper density is the time component of the particle number current in the comoving orthonormal frame. In this frame, orthonormal spatial momentum is $p_i/a_i$. The invariant mass-shell measure has an inverse energy factor and the number-current time component multiplies by energy, canceling it (in the normalization where density is particle count). Thus the proper density is $\int f\,d^3(p_i/a_i)=t^{-Q}\int f\,dp$, with no extra $\gamma$ weighting. This establishes the count convention and distinguishes dilution from genuine mixing.

Since $f$ is constant along characteristics, change variables by the exact volume-preserving phase flow and use \eqref{eq:disp} to obtain
\begin{align}
 \widehat n(t,k)&=\int w_k(p^0)
     \exp\{ik_1p_2(t)/\beta-ik_2p_1(t)/\beta\}\,dp^0,\label{eq:fourier}\\
 w_k(p^0)&=\widehat f_1(k,p^0)
      \exp\{-ik_1p_2^0/\beta+ik_2p_1^0/\beta\},\notag
\end{align}
where $\widehat f_1(k,p)=\int e^{-ik\cdot x} f_1(x,p)\,dx$ and $k_3=0$. The mean count is conserved. The fixed complex weight $w_k$ is bounded, integrable, and supported in $K$.

\section{Uniform action and phase asymptotics}
Introduce the area-preserving ellipse variables
\[
 P_1=t^{-\alpha}p_1,\quad P_2=t^\alpha p_2,\quad z=p_3,
 \qquad (P_1,P_2)=\sqrt{2I}(\cos\theta,\sin\theta).
\]
For nonzero transverse momentum $I>0$. Define the signed angular frequency at fixed action by
\[
 \Omega(t,j,z)=\frac{\beta t^{-s}}{\sqrt{1+(2jt^{-s}+z^2t^{-2q_3})/c^2}} .
\]
The exact equations, with $\Omega$ evaluated at $(t,I(t),z)$, are
\begin{align}
 \dot P_1&=-\alpha P_1/t+\Omega P_2,&
 \dot P_2&=\alpha P_2/t-\Omega P_1,\\
 (\log I)'&=-2\alpha\cos(2\theta)/t,&
 \theta'&=-\Omega+\alpha\sin(2\theta)/t .\label{eq:angle}
\end{align}
We use angles modulo $2\pi$ and continuous lifts along individual trajectories.

\begin{lemma}\label{lem:asym}
On $K$ there exist continuous limiting action $J>0$ and circle angle $\vartheta$ with $0<J_-\le J\le J_+<\infty$. Put
\[
 \Phi_t(j,z)=\int_1^t\Omega(u,j,z)\,du.
\]
Uniformly on $K$,
\begin{gather}
 I(t)-J = O(t^{s-1}),\\
 \theta(t)+\Phi_t(J,z)-\vartheta
   =O(t^{s-1}+t^{-s})\quad\text{on the circle},\\
 p_2(t)=O(t^{-\alpha}),\\
 p_1(t)=t^\alpha\sqrt{2J}\cos(\vartheta-\Phi_t(J,z))
     +O(t^{\alpha+s-1}+t^{\alpha-s}).\label{eq:unscaled}
\end{gather}
Both error powers in \eqref{eq:unscaled} are strictly negative.
\end{lemma}
\begin{proof}
Initially \eqref{eq:angle} gives $I(1)t^{-2\alpha}\le I(t)\le I(1)t^{2\alpha}$. Because $2\alpha<s$, the Lorentz factor $\gamma=(1+(2It^{-s}+z^2t^{-2q_3})/c^2)^{1/2}$ approaches one uniformly and is bounded away from zero. Along orbits, $(It^{-s})'=(I'/I-s/t)It^{-s}=O(t^{2\alpha-s-1})$ and the axial term has derivative $O(t^{-2q_3-1})$. Consequently $\gamma'=O(t^{-1})$ and $\frac{d}{dt}\Omega(t,I(t),z)=O(t^{-s-1})$. Since $s<1$ and $\beta\ne0$, for sufficiently large $t$ the angular speed has fixed sign and $|\theta'|\asymp t^{-s}$ uniformly. Differentiating the angular equation now gives $\theta''=O(t^{-s-1})$.

For $g(t)=(2t\theta')^{-1}$ we have $g=O(t^{s-1})$ and $g'=O(t^{s-2})$. For large $T$ and $U>T$,
\[
 \int_T^U\frac{\cos(2\theta)}{t}\,dt
 = [g\sin(2\theta)]_T^U-\int_T^U g'\sin(2\theta)\,dt .
\]
The analogous formula for $\sin(2\theta)$ uses $-\cos(2\theta)$. The boundary term at infinity vanishes and both tails are $O(T^{s-1})$. This proves uniform convergence of $\log I$ to a finite limit, uniformly bounded by its compact initial band and uniform tail estimate. Its exponential $J$ is bounded above and away from zero, and exponentiation gives $I-J=O(t^{s-1})$.

For nonnegative $j$, differentiation of the actual frequency gives $|\partial_j\Omega|\le |\beta|c^{-2}t^{-2s}$. Hence
\[
 |\Omega(t,I,z)-\Omega(t,J,z)|=O(t^{-s-1}).
\]
By \eqref{eq:angle}, the derivative of $\theta+\Phi_t(J,z)$ is the sum of this integrable difference (with sign) and $\alpha\sin(2\theta)/t$. Their tails are $O(t^{-s})$ and $O(t^{s-1})$. We obtain the stated circular phase limit. Uniform limits of continuous finite-time maps are continuous, using the circle topology for the angle. Finally substitute these limits in $p_2=t^{-\alpha}\sqrt{2I}\sin\theta$ and $p_1=t^{\alpha}\sqrt{2I}\cos\theta$. Since $I,J$ stay away from zero, the angle and action errors imply \eqref{eq:unscaled}; the powers are $-27/40$ and $-37/120$, respectively. In particular the phase error in the original momentum, not only in the rescaled variable, vanishes.
\end{proof}

\section{The limiting momentum measure}
The limit in Lemma~\ref{lem:asym} does not assert a differentiable or injective limiting chart. This is relevant because the angular test in \eqref{eq:fourier} oscillates on a shrinking scale. Instead, the exact finite-time current-action twist is used:
\[
 \mathcal F_t(p^0)=\left(I(t),\theta(t)+\Phi_t(I(t),z)\pmod{2\pi},z\right).
\]
On the punctured momentum space this is a bijective smooth map into $\mathcal M=(0,\infty)\times\T\times\mathbb R$. Indeed, the momentum flow preserves $dp$, the ellipse scaling has determinant one, and polar coordinates give $dP_1\,dP_2=dI\,d\theta$. The remaining shift in angle at \emph{current} action $I$ is a shear with determinant one and inverse given by the negative shift. Thus, with $m=dj\,d\vartheta\,dz$ (unnormalized angular Lebesgue measure),
\begin{equation}\label{eq:m}
 (\mathcal F_t)_\#dp=m .
\end{equation}
On the entire momentum space the omitted transverse axis is Lebesgue null.

The phase defined with the current rather than limiting action is asymptotically equivalent: since $2s<1$, uniformly for $j\ge0$,
\[
 |\partial_j\Phi_t(j,z)|\le C\int_1^t u^{-2s}\,du\le Ct^{1-2s},
 \qquad
 |\Phi_t(I(t),z)-\Phi_t(J,z)|\le Ct^{-s}.
\]
It follows that $\mathcal F_t\to \mathcal F_\infty=(J,\vartheta,z)$ uniformly on $K$. For each nonnegative continuous compactly supported test $\varphi$ on $\mathcal M$, \eqref{eq:m} therefore gives
\[
 \int_K \varphi(\mathcal F_\infty(p))\,dp
 =\lim_{t\to\infty}\int_K \varphi(\mathcal F_t(p))\,dp
 \le\int_{\mathcal M}\varphi\,dm .
\]
The resulting Radon measure inequality $(\mathcal F_\infty)_\#(1_Kdp)\le m$ precludes singular concentration even if the limiting chart has no known differentiability. In particular the weighted pushforward of $w_k\,dp$ has total variation at most $\|w_k\|_\infty m$ and is supported in a compact subset of $\mathcal M$ with $j\ge J_->0$. By Radon--Nikodym it is
\begin{equation}\label{eq:measure}
 (\mathcal F_\infty)_\#(w_kdp)=h_k(j,\vartheta,z)\,dj\,d\vartheta\,dz,
 \qquad h_k\in L^1(\mathcal M),\quad
 \|h_k\|_1\le\|w_k\|_1.
\end{equation}
This is a fixed density for each fixed datum and mode. The proof has used convergence of finite-time measures only against fixed continuous tests; it has not interchanged weak convergence with a moving oscillatory test.

\section{Directional Fourier asymptotics}
For $k_2=0$, Lemma~\ref{lem:asym} and $|e^{iu}-1|\le |u|$ in \eqref{eq:fourier} show that
\[
 \left|\widehat n(t,k)-\int w_k\,dp\right|
 \le C|k_1/\beta|\|w_k\|_1t^{-\alpha}.
\]
This establishes \eqref{eq:fast}. To prove true persistence, for any fixed nonzero $k_1$ choose $0\le g\in C_c^\infty(\mathbb R^3)$ nontrivial inside a band as specified above, and $0<\eta<1$. The fixed datum
\[
 f_1(x,p)=g(p)[1+\eta\cos(k_1x_1+k_1p_2/\beta)]
\]
is nonnegative, with positive total count. For $k=(k_1,0,0)$ its weight is exactly $\eta g/2$; the limiting normalized contrast coefficient is $\eta/2$.

For $k_2\ne0$, insert the \emph{unscaled} approximation \eqref{eq:unscaled} and $p_2=O(t^{-\alpha})$ into \eqref{eq:fourier}. The error tends to zero uniformly in the orbit labels before integration (for each fixed $k$), so the exact fixed measure \eqref{eq:measure} gives
\begin{align}
 \widehat n(t,k)&=\int h_k(j,\vartheta,z)
    e^{-iR_t(j)\cos(\vartheta-\Phi_t(j,z))}
    \,dj\,d\vartheta\,dz+o(1),\label{eq:osc}\\
 R_t(j)&=(k_2/\beta)t^\alpha\sqrt{2j}.\notag
\end{align}
On the support, $|R_t(j)|\to\infty$ uniformly.

\begin{lemma}\label{lem:RL}
For every $u\in L^1(\T)$,
\[
 \lim_{|R|\to\infty}\sup_{\phi\in\T}
 \left|\int_\T u(\theta)e^{-iR\cos(\theta-\phi)}\,d\theta\right|=0.
\]
\end{lemma}
\begin{proof}
Approximate $u$ by a trigonometric polynomial in $L^1$; the integral of the difference is bounded by its $L^1$ norm independently of $R,\phi$. For a harmonic $e^{im\theta}$, translate $\theta$ by $\phi$ to extract the unit-modulus factor $e^{im\phi}$. The remaining integral is a Fourier transform of an $L^1([-1,1])$ function: use $y=\cos\theta$ on each monotonic semicircle, whose absolute Jacobian is $1/\sqrt{1-y^2}$. The numerator is bounded and the endpoint singularities are integrable. Ordinary Riemann--Lebesgue yields convergence to zero for every fixed harmonic. Sending the approximation error to zero proves the claimed shift-uniform limit.
\end{proof}
For almost every $(j,z)$ the angular slice of $h_k$ is $L^1$. Lemma~\ref{lem:RL} applies with its fixed slice and moving $(R_t(j),\Phi_t(j,z))$. The angular integral is dominated by the $L^1$ norm of that slice, integrable in $(j,z)$ by Fubini. Dominated convergence in \eqref{eq:osc} proves \eqref{eq:slow}.

For contrast with the fixed-data theorem, at each target time $T'>1$ and fixed $k_2\ne0$ take a separate initial datum
\[
 f_1^{T'}(x,p)=g(p)[1+\eta\cos(k_2x_2+k_2X_2(T',p))].
\]
Each is smooth by finite-time flow regularity, nonnegative, and has the same compact support and a common amplitude bound. Formula \eqref{eq:disp}, or direct transport, makes the Fourier coefficient at $(0,k_2,0)$ and $t=T'$ exactly $\eta\int g/2$, i.e., the normalized coefficient $\eta/2$. Hence the supremum over this bounded class cannot vanish with time. For each individual member, however, the slow-axis coefficient tends to zero once that member is fixed. No uniform bound on momentum derivatives of this family is assumed; the example does not settle rates under stronger regularity caps. This completes the proof of Theorem~\ref{thm:main}.

\section{Scope and relation to prior work}
The exact covariant Lorentz equation is standard; Trent et al.~\cite{trent} use it as their starting point for a guiding-center approximation with scale separation. Here the constant coordinate field and homogeneous metric give exact transverse displacements, with no averaging assumption. Fajman and Urban~\cite{fu} study charged self-interacting plasmas in isotropically expanding Newtonian Vlasov--Poisson cosmology; their nonlinear damping is a result about density contrast near a reference equilibrium under Gevrey assumptions. Cao and Li~\cite{cl} establish vacuum stability for a coupled relativistic Vlasov--Maxwell--Boltzmann system in Minkowski space. Those results do not by themselves determine the directional contrast of the prescribed triaxial transport model here.

At the frozen unequal tuple, the rotation diverges but the faster-axis displacement approaches a finite orbit-dependent value; the slower-axis displacement has growing oscillatory amplitude. It is the asymptotic distribution in action and angle, not merely the growing phase, that makes the second mechanism mix. The displayed limits are for transverse modes of the comoving count (or normalized contrast); unnormalized proper density has the additional $t^{-Q}$ dilution. We claim neither an axial-mode theorem, a result for arbitrary expansion exponents, nor a uniform slow-axis rate. The exact displacement identities can fail upon adding self-consistent perturbed forces. Thus persistence is not a counterexample to a separate nonlinear theorem; no nonlinear echo or stability law, Einstein or Maxwell evolution, or experimental implementation is asserted.

\paragraph{Reproducibility.} The accompanying two symbolic diagnostic scripts (Python 3 and SymPy) check exact mechanical identities, not the analytic mixing argument.
\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, proof checking and manuscript preparation.

\end{document}